\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage{hyperref}

\definecolor{rowink}{HTML}{145C62}
\definecolor{rowlight}{HTML}{E4F1F0}
\definecolor{colink}{HTML}{97501E}
\definecolor{collight}{HTML}{FAEBDD}
\definecolor{axisink}{HTML}{53606B}
\tikzset{rnode/.style={circle,draw=rowink,fill=rowlight,very thick,inner sep=0pt,minimum size=4.5mm},
         cnode/.style={rectangle,draw=colink,fill=collight,very thick,inner sep=0pt,minimum size=4.0mm}}

\newcommand{\GridOrdersFigure}{%
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.94cm,y=.57cm,font=\small]
\begin{scope}
\node[font=\small\bfseries] at (1.5,3.15) {Row-first};
\foreach \y in {0,1}{\filldraw[fill=rowlight,draw=rowink,rounded corners=3pt] (0,\y+.07) rectangle (3,\y+.92);}
\foreach \x/\s in {.5/x,1.5/y,2.5/z}{\node at (\x,2.38) {$\s$};}
\node at (-.38,1.5) {$a$}; \node at (-.38,.5) {$b$};
\foreach \x/\n/\m in {.5/1/6,1.5/2/5,2.5/3/4}{\node at (\x,1.5) {\n};\node at (\x,.5) {\m};}
\end{scope}
\begin{scope}[xshift=6.2cm]
\node[font=\small\bfseries] at (1.5,3.15) {Column-first};
\foreach \x in {0,1,2}{\filldraw[fill=collight,draw=colink,rounded corners=3pt] (\x+.035,0) rectangle (\x+.965,2);}
\foreach \x/\s in {.5/x,1.5/y,2.5/z}{\node at (\x,2.38) {$\s$};}
\node at (-.38,1.5) {$a$}; \node at (-.38,.5) {$b$};
\foreach \x/\n/\m in {.5/1/2,1.5/4/3,2.5/5/6}{\node at (\x,1.5) {\n};\node at (\x,.5) {\m};}
\end{scope}
\end{tikzpicture}
\caption{The numbers are ranks in two orders of the same six points. On the left the two rows read their columns in opposite directions. On the right only the middle column puts \(b\) before \(a\). Such variation inside the blocks provides the orders missing from ordinary lexicographic sorting.}\label{fig:grid}
\end{figure}}

\newcommand{\IncidenceFigure}{%
\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[x=.48cm,y=.55cm]
  \foreach \i in {0,...,6}{\coordinate (f\i) at (\i,{mod(\i,2)*1.18});}
  \draw[axisink,thick] (f0)--(f1)--(f2)--(f3)--(f4)--(f5)--(f6);
  \foreach \i in {1,3,5}{\node[rnode] at (f\i) {};}
  \foreach \i in {0,2,4,6}{\node[cnode] at (f\i) {};}
  \node at (3,-2.45) {A forest};
\end{scope}
\begin{scope}[xshift=5.15cm]
  \foreach \i in {0,...,5}{\coordinate (s\i) at ({60*\i}:0.74cm);}
  \draw[axisink,thick] (s0)--(s1)--(s2)--(s3)--(s4)--(s5)--cycle;
  \foreach \i in {0,2,4}{\node[rnode] at (s\i) {};}
  \foreach \i in {1,3,5}{\node[cnode] at (s\i) {};}
  \node at (0,-1.35) {A six-cycle};
\end{scope}
\begin{scope}[xshift=9.1cm]
  \coordinate (a) at (-.78,.55); \coordinate (b) at (.78,.55);
  \coordinate (c) at (.78,-.55); \coordinate (d) at (-.78,-.55);
  \draw[axisink,thick] (a)--node[above,font=\scriptsize] {2} (b)--(c)--node[below,font=\scriptsize] {2} (d)--cycle;
  \node[rnode] at (a) {}; \node[rnode] at (c) {};
  \node[cnode] at (b) {}; \node[cnode] at (d) {};
  \node at (0,-1.35) {Two doubled cells};
\end{scope}
\end{tikzpicture}
\caption{Each edge is one occupied cell. Circles represent prefixes and squares represent next symbols. All three examples have six points. In the last graph, two edges each represent two points with the same prefix and next symbol.}\label{fig:incidence}
\end{figure}}

\newcommand{\DerivativeFigure}{%
\begin{figure}[htbp]\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\begin{scope}[x=1.22cm,y=.53cm]
\node[font=\small\bfseries] at (3.13,3.85) {Difference of row values};
\draw[axisink,->] (1.73,0)--(4.62,0) node[right] {$t$};
\draw[axisink!65,densely dashed] (2.25,0)--(2.25,.5625) (4.25,0)--(4.25,1.5625);
\draw[rowink,very thick,domain=1.83:4.52,samples=55,smooth] plot (\x,{(\x-3)^2});
\foreach \x/\y in {2.25/.5625,3/0,4.25/1.5625}{\fill[rowink] (\x,\y) circle (1.7pt);}
\foreach \x/\name in {2.25/u,3/V,4.25/v}{\node[below] at (\x,-.04) {$\name$};}
\node[rowink] at (3.2,2.62) {$p(t)=(t-3)^2$};
\end{scope}
\begin{scope}[xshift=6.0cm,x=1.22cm,y=.53cm]
\node[font=\small\bfseries] at (3.13,3.85) {Difference of derivatives};
\draw[axisink,->] (1.73,0)--(4.62,0) node[right] {$t$};
\draw[axisink!65,densely dashed] (2.25,0)--(2.25,-1.5) (4.25,0)--(4.25,2.5);
\draw[colink,very thick] (1.9,-2.2)--(4.48,2.96);
\foreach \x/\y in {2.25/-1.5,3/0,4.25/2.5}{\fill[colink] (\x,\y) circle (1.7pt);}
\node[above] at (2.25,0) {$u$}; \node[below right,inner sep=1.5pt] at (3,0) {$V$}; \node[below] at (4.25,0) {$v$};
\node[colink] at (2.88,2.58) {$p'(t)=2(t-3)$};
\end{scope}
\end{tikzpicture}
\caption{Take \(P_a(t)=t^2+9\) and \(P_b(t)=6t\). Their difference has a double root at \(V=3\) and is positive at both column arguments \(u=2.25,\ v=4.25\). The derivative is negative at \(u\) and positive at \(v\), so ordering by the first derivative reverses the row comparison.}\label{fig:derivative}
\end{figure}}

\newcommand{\DoubledFigure}{%
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.84cm,y=.56cm,font=\small]
\begin{scope}
\node[font=\small\bfseries] at (2,1.53) {Cell-first};
\filldraw[fill=rowlight,draw=rowink,rounded corners=3pt] (.02,-.47) rectangle (1.97,.47);
\filldraw[fill=collight,draw=colink,rounded corners=3pt] (2.03,-.47) rectangle (3.98,.47);
\foreach \x/\t in {.5/A_0,1.5/A_1,2.5/B_0,3.5/B_1}{\node at (\x,0) {$\t$};}
\node at (1,-1.08) {cell \(A\)};\node at (3,-1.08) {cell \(B\)};
\end{scope}
\begin{scope}[xshift=6.45cm]
\node[font=\small\bfseries] at (2,1.53) {Bit-block first};
\draw[axisink,rounded corners=3pt] (.02,-.47) rectangle (1.97,.47);
\draw[axisink,rounded corners=3pt] (2.03,-.47) rectangle (3.98,.47);
\foreach \x/\t/\co in {.5/A_0/rowink,1.5/B_0/colink,2.5/B_1/colink,3.5/A_1/rowink}{\node[\co] at (\x,0) {$\t$};}
\node at (1,-1.08) {bit \(0\)};\node at (3,-1.08) {bit \(1\)};
\end{scope}
\end{tikzpicture}
\caption{When the two doubled pairs have the same splitting tag, the indicated bit separates one member of each pair from the other. In the displayed block-first order \(B\) stays together and \(A\) is split. Both pairs cannot stay together in any such order. Only the four members of the doubled cells are shown.}\label{fig:doubled}
\end{figure}}

\hypersetup{colorlinks=true,linkcolor=rowink,citecolor=rowink,urlcolor=rowink,
  pdftitle={Thirty-two orders on every six-set},pdfsubject={Partial shattering by permutations}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem*{mainthm}{Main theorem}
\newcommand{\restr}{\mathord{\upharpoonright}}
\newcommand{\bookcite}[2]{\href{#1}{\emph{#2}}}
\title{Thirty-two orders on every six-set\\[4pt]
  \large Partial shattering at the five- and six-point thresholds}
\author{}
\date{\small Proofs and People discussion draft \(\cdot\) November 2026}
\begin{document}
\maketitle
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000055}{\underline{Proofs and People project P000055}} to join the team or volunteer to coordinate it.\par}\medskip

\begin{abstract}\noindent
A family of \(O((\log n)^{6/7}\log\log n)\) permutations of \([n]\) induces at least
32 different orders on every six-element subset. Girão, Michel and Tamitegama
proved that 33 orders require a family of logarithmic size. These bounds settle
the six-point case of their Conjecture~4.2. The central construction assigns a
polynomial to each row of a grid. Two equal polynomial values at a cut force
a derivative to reverse the row comparison on opposite sides of that cut.
This gives enough orders on a \(2\times3\) grid. A decomposition according to
prefixes and next symbols extends the result to all six-sets. A shorter use of
the same decomposition gives the five-point threshold.
\end{abstract}

\section{The threshold and its history}\label{sec:intro}
How many different views of the same six objects can a short list of rankings
guarantee? For a family \(\mathcal P\) of total orders of \([n]=\{1,\ldots,n\}\),
call \(X\) \emph{\(t\)-shattered} if \(\{\pi\restr X:\pi\in\mathcal P\}\)
contains at least \(t\) different orders. Let \(f_k(n,t)\) be the least size of a
family that \(t\)-shatters every \(k\)-set. A family must work on all
\(\binom nk\) choices of \(X\) simultaneously. Throughout, \(k\) is fixed and
logarithms are to base two unless specified otherwise.

\begin{mainthm}
For sufficiently large \(n\),
\[
       f_6(n,32)=O\!\left((\log n)^{6/7}\log\log n\right).
\]
Among \(1\le t\le 6!\), one has \(f_6(n,t)=o(\log n)\) exactly when
\(t\le32\).
\end{mainthm}

The equivalence follows from monotonicity in \(t\) and the logarithmic lower
bound of Girão, Michel and Tamitegama for \(t>2^{k-1}\)~\cite[Theorem~1.4]{GMT}.
Their square-root lower bound at \(t=32\) leaves the exact growth of
\(f_6(n,32)\) open. In particular the exponent \(6/7\) is an upper bound.

\paragraph{From suitable orders to partial shattering.}
Dushnik~\cite{Dushnik} studied the requirement that a designated element of a
small set come first in at least one order. Allowing each element in turn to
come first already gives \(k\) distinct orders on a \(k\)-set. Spencer's paper
on scrambling orders~\cite{Spencer} treated the much stronger requirement of
realizing all \(k!\) orders, for which \(\Theta_k(\log n)\) permutations are
necessary and sufficient when \(k\ge3\). A construction of Hajnal and
Spencer recorded there yields the doubly logarithmic upper bound for suitable
orders. In its binary form this construction reverses the directions of chosen
bits in a lexicographic comparison. Girão, Michel and Tamitegama explain the
equivalence in~\cite[Section~3 and note~4]{GMT}. In design theory the
full-shattering objects are also called \emph{sequence covering arrays}.
Chee, Colbourn, Horsley and Zhou~\cite{CCHZ} studied their sizes and gave
constructions, including a recursive product for triples.

Füredi~\cite{Furedi} considered monotone conditions on the set of orders
observed and asked whether constant, doubly logarithmic and logarithmic
growth were the only possibilities. Johnson and Wickes~\cite{JW} studied
the numerical condition \(t\)-shattering, determined the three-point
function, and proved logarithmic growth whenever \(t>2(k-1)!\).
Girão, Michel and Tamitegama~\cite[Theorem~1.3]{GMT} discovered a fourth
regime of order \(\sqrt{\log n}\), settled all four-point parameters, and
proved the logarithmic lower bound at \(t>2^{k-1}\). Their proof finds a
\(k\)-set \(x_1,\ldots,x_k\) on which each \(x_j\) is either before or after
all the later \(x\)'s in every order of a small family. Those \(k-1\) binary
choices allow at most \(2^{k-1}\) restrictions. Their Conjecture~4.2 asks
whether a sublogarithmic family can always attain that last value.

For six points their published upper bound of order \(\sqrt{\log n}\)
reaches \(t=12\). The present proof reaches \(32\). For five points
Appendix~\ref{sec:five} gives
\(f_5(n,16)=O(\sqrt{\log n\,\log\log n})\), with logarithmic growth starting
at \(17\). The six-point proof uses only the published four-point bound.

\paragraph{The grid that motivates the construction.}
On the six cells of a \(2\times3\) grid, order the rows, then use the same
column order in each row. This gives \(2!\,3!=12\) restrictions. Exchanging
the coordinate priorities gives another twelve, still short of \(32\).
Figure~\ref{fig:grid} shows how changing the inner order from block to block
permits further restrictions. The issue is to do this for \emph{every}
choice of two rows and three columns with one small family of permutations.
\GridOrdersFigure

The comparison-vector viewpoint already appears in the concluding section
of~\cite{GMT}. The authors explain how the clique colourings of Eichhorn and
Mubayi~\cite{EM} inspired their construction, and discuss the generalized
Ramsey colourings of Conlon, Fox, Lee and Sudakov~\cite{CFLSeg}.
We use the related \emph{grid} problem of the latter authors~\cite{CFLSgrid}:
an alternating rectangle has matching colours on both pairs of opposite edges.
Here the colour of an edge records how a collection of orders compares its
endpoints. Every component of that record must come from a total order.
Section~\ref{sec:polygrid} constructs such comparisons and counts how many
different six-point orders they yield.

\section{Words, prefix classes and cycles}\label{sec:setup}
We first record two facts that will be used with several encodings of the
ground set.

\begin{lemma}[Signs on a bounded number of positions]\label{lem:sign}
For fixed \(s\), a collection of \(O_s(1+\log(K+1))\) maps
\([K]\to\{-1,1\}\) realizes every assignment on at most \(s\) prescribed
positions. Consequently, on any universe encoded in \(m\) bits,
\(O_s(1+\log(m+1))\) signed lexicographic orders realize at least
\(2^{\lceil\log_2 v\rceil}\) orders on every set of \(1\le v\le s\) labels.
\end{lemma}
\begin{proof}
There are at most \((2K+1)^s\) prescriptions. A uniformly random map
realizes a given one with probability at least \(2^{-s}\). Taking a suitable
constant times \(1+\log(K+1)\) independent maps and summing the failure
probabilities proves the first assertion. This is the binary covering
property, dual to the independent set families of Kleitman and
Spencer~\cite{KS}.

For the second assertion, compare bit strings lexicographically, with the
direction \(0<1\) or \(1<0\) chosen separately at each position. In the
binary prefix tree (trie) of \(v\) strings, some prefix branches at each
of at least \(\lceil\log_2 v\rceil\) different positions: one position can
at most double the number of occupied prefixes. At most \(v-1\) positions
branch. Flipping a sign at any branching position reverses the comparison
of two strings first differing there. Thus all assignments to those positions
give distinct orders, and the first assertion supplies them. This is the
signed lexicographic construction used in~\cite[Theorem~1.6]{GMT}.
\end{proof}

Encode the elements of \([n]\) by distinct words in \([b]^d\). For \(X\) a
fixed \(k\)-set of words, and \(i\in[d]\), a \emph{row} is a prefix of length
\(i-1\) occurring on \(X\), and a \emph{column} is a symbol occurring at \(i\).
Join a row to a column if the corresponding cell contains a word of \(X\).
Use a single edge per occupied cell and keep its number of words as a
multiplicity. In the prefix tree of \(X\) this edge records an occupied child
at level \(i\). Different rows at that level may have children with the same
symbol. Figure~\ref{fig:incidence} illustrates three possibilities.
\IncidenceFigure

\begin{lemma}[Two ways to order the words]\label{lem:incidence}
There is a family of \(O_k(\log(bd+1))\) lexicographic orders with the
following property. If all the incidence graphs of \(X\) are forests, the
family induces at least \(2^{k-1}\) orders on \(X\). If the graph at some
\(i\) has a cycle, every order on \(X\) that keeps its row classes contiguous
differs from every order that keeps its column classes contiguous.
\end{lemma}
\begin{proof}
Use the alphabet-order family of~\cite[Lemma~3.1]{GMT}. It can prescribe
the order on at most \(k\) symbols at each of at most \(k-1\) positions.
Indeed there are at most \((bd+1)^{O_k(1)}\) such prescriptions. Choosing
uniform, independent alphabet orders at every position meets each one with
probability bounded below in terms of \(k\).

Give the children of each branching prefix an arbitrary order. At any one
level these local orders extend to a single alphabet order if the incidence
graph is a forest. Root each component at a row and visit rows in increasing
distance from the root. Each new row meets previously ordered symbols in
at most one symbol, so its local order can be inserted without changing any
previous comparison. Concatenate the orders for different components. At
most \(k-1\) levels branch. Writing \(s_v\) for the number of children of
an internal vertex of the prefix tree, the resulting distinct restrictions
number at least
\[
       \prod_v s_v!\ \ge\ 2^{\sum_v(s_v-1)}=2^{k-1}.
\]
The sum equals the number of leaves minus one by counting tree edges.

For the cycle assertion, suppose both row and column classes were intervals.
Read the occupied cells in order, suppressing consecutive repeats. Upon
entering a different row one enters it for the first time, and the same
holds for a different column. Each new edge therefore has a previously
unvisited endpoint. This precludes a cycle.
\end{proof}

\section{Two rows, three columns}\label{sec:polygrid}
Let \(R\) and \(C\) be finite row and column sets. We will construct two
families of orders on \(R\times C\). One keeps the rows together and allows
each row its own order on the columns. The other keeps the columns together
and uses row orders that depend on the column. The following elementary
case of the Budan--Fourier theorem is the link between them
\cite[Section~2.2]{BPR}.

\begin{lemma}\label{lem:derivative}
Let \(p\ne0\) be a real polynomial with a root in \((u,v)\). Suppose every
derivative of \(p\) that is not identically zero, including \(p\) itself,
is nonzero at \(u\) and at \(v\). Then \(p^{(j)}(u)\) and \(p^{(j)}(v)\)
have opposite signs for some \(j\ge0\).
\end{lemma}
\begin{proof}
Suppose each nonzero derivative has the same sign at both endpoints. We
show by induction on the degree that \(p\) has no root in \([u,v]\).
This holds for a nonzero constant. Otherwise the induction hypothesis
applied to \(p'\) makes \(p'\) nonzero throughout \([u,v]\). Thus \(p\)
is monotone there, and its two nonzero endpoint values have the same
sign. It cannot vanish in between.
\end{proof}
\DerivativeFigure

\subsection{Orders on the two axes}\label{sec:orders}
Write \(S=\max(1,\lceil\log_2 |R|\rceil)\) and
\(T=\max(1,\lceil\log_2 |C|\rceil)\). We give the construction with two
free positive integer parameters \(D,W\), since the two axes have quite
different sizes in the six-point proof.

\paragraph{Labels.}
Put \(Q=\lceil 2^{S/D}\rceil\). Assign distinct integer polynomials \(P_a\)
to the rows \(a\), of degree less than \(D\) and with coefficients in
\(\{0,\ldots,Q-1\}\). There is room since \(Q^D\ge2^S\). Give the
columns distinct binary labels of length \(T\). Pad these to \(HW\) bits,
where \(H=\lceil T/W\rceil\), and view each label as \(H\) blocks of \(W\)
bits. Write \(v_h(c)\) for the integer represented by block \(h\) of
column \(c\).

Within a block a binary prefix has two children, representing the left
and right halves of a dyadic interval in \(\{0,\ldots,2^W-1\}\). If the
right half starts at \(s\), put \(V=2s-1\). Different within-block nodes
give different odd numbers \(V\). Fix \(\xi\in(0,1)\) transcendental.
Thus column block values \(v_1,v_2\) on opposite sides of this cut satisfy
\[
                  2v_1+\xi<V<2v_2+\xi
\]
when \(v_1<v_2\). The shift keeps the arguments away from roots of all
nonzero integer polynomials. For any one finite construction one could
instead exclude the finitely many bad shifts.

\paragraph{Ordering the columns inside a row.}
Within row \(a\), use a lexicographic order on the binary column trie.
At a node in block \(h\), control the direction of its two children by
the sign attached to the label
\[
                          (h,V,P_a(V)).
\]
An arbitrary choice of these signs is a total order: at each node it
simply chooses which whole child subtree comes first. Nodes with the
same label use the same sign. Along a single root-to-leaf path, distinct
nodes have different pairs \((h,V)\), since they occupy different blocks
or different nodes of a single block. This observation will separate the
two branching nodes of any three column labels.

Write \(K\) for the number of possible sign labels. Since \(V<2^{W+1}\)
and \(|P_a(V)|\le DQ\,2^{(W+1)D}\),
\begin{equation}\label{eq:labels}
          \log(K+1)=O\!\left(1+\log(H+1)+\log(D+1)+S/D+DW\right).
\end{equation}
By Lemma~\ref{lem:sign}, \(O(1+\log(K+1))\) assignments suffice to
prescribe signs independently on any six different labels. Use each
assignment with each selected outer order on \(R\).

\paragraph{Ordering the rows inside a column.}
Include a fixed order on \(R\) and its reverse as within-column orders,
the same in every column. Also, for every \(h\in[H]\) and \(0\le j<D\),
sort the rows in column \(c\) by increasing
\[
                         P_a^{(j)}(2v_h(c)+\xi).
\]
Break ties by a fixed row order and include the reverse of the resulting
within-column order in every column. Two rows tie at such an argument
only when their derivative polynomials are identical. There are at most
\(2+2HD\) within-column rules. Use each with each selected outer order
on \(C\).

\paragraph{What happens on a rectangle.}
Take rows \(a,b\) and columns \(c,c'\). At the first differing bit of
\(c,c'\) let the block and cut be \(h,V\). If \(P_a(V)\ne P_b(V)\),
the two rows have different sign labels, so their comparisons of \(c,c'\)
can be prescribed independently. If \(P_a(V)=P_b(V)\), the nonzero
polynomial \(P_a-P_b\) has a root at \(V\) between the two column
arguments. Lemma~\ref{lem:derivative} provides a derivative that orders
\(a,b\) in opposite ways in columns \(c,c'\). Its reverse provides the
other such pattern. Together with the two constant comparisons, these
are all four possible patterns in the vertical direction. Thus on either
outcome one direction has four patterns and the other has at least two.
Each permits two outer orders. The row-first and column-first restrictions
are disjoint by Lemma~\ref{lem:incidence}, so we get at least
\(2\cdot4+2\cdot2=12\) restrictions on the rectangle.

\subsection{Counting the orders on the full grid}
\begin{theorem}\label{thm:grid}
If \(|R|,|C|\le N\), there is a family of
\(O((\log N)^{3/4}\log\log N)\) orders of \(R\times C\) inducing at
least \(32\) orders on every \(A\times B\) with \(|A|=2, |B|=3\),
for sufficiently large \(N\). The axes may be interchanged.
\end{theorem}
\begin{proof}
Use both fixed outer row directions and signed binary outer column orders.
For \(A=\{a,b\}\), the three labels in \(B\) have two branching nodes
in their binary trie. One is an ancestor of the other. Their \((h,V)\)
pairs and their bit positions are distinct. Let \(t\in\{0,1,2\}\) count
those of the two nodes at which the row polynomial values differ.
Each of these nodes supplies two independent signs, and each other
node supplies one. The \(2+t\) free signs and the two outer row orders
give at least \(2^{3+t}\) row-first restrictions.

Each within-column rule yields a three-entry sign vector, its comparisons
of \(a,b\) in the three columns. Both constant vectors are available.
If \(t=1\), a pair of columns first differing at the equal-value node
has opposite signs for some derivative. This adds a nonconstant vector
and its negative. If \(t=0\), \emph{every} pair of columns has opposite
signs in some derivative rule. A single nonconstant vector and its
negative partition three columns into at most two types. Distinguishing
all three columns therefore takes at least two pairs of opposite
nonconstant vectors. Together with the constants this yields at least
six vectors. Each vector can be used with any of the four outer column
orders supplied by the two branching bit positions.

\begin{center}\small
\begin{tabular}{@{}cccc@{}}
\toprule
Unequal-value nodes \(t\)&Row-first&Column-first&Total guaranteed\\
\midrule
0&\(8\)&\(4\cdot6=24\)&32\\
1&\(16\)&\(4\cdot4=16\)&32\\
2&\(32\)&\(4\cdot2=8\)&40\\
\bottomrule
\end{tabular}
\end{center}
The two columns of counts enumerate disjoint restrictions because the grid
contains a rectangle. For the size bound put \(L_N=\max(2,\lceil\log_2 N\rceil)\),
\(D=\lceil L_N^{1/4}\rceil\), and \(W=\lceil L_N^{1/2}\rceil\).
Both \(\log(K+1)\) in~\eqref{eq:labels} and \(HD\) are \(O(L_N^{3/4})\).
The signed binary outer orders cost \(O(\log(L_N+1))\) by
Lemma~\ref{lem:sign}. This proves the stated bound. The counting argument
itself worked for every \(D,W\).
\end{proof}

\section{From a grid to an arbitrary six-set}\label{sec:six}
Put \(L=\lceil\log_2(n+1)\rceil\),
\(d=\lceil L^{1/7}\rceil\), and \(b=\lceil n^{1/d}\rceil\).
Take the word representation from Section~\ref{sec:setup}.
Lemma~\ref{lem:incidence} already deals with every six-set whose incidence
graphs are forests. We describe families for each of the \(d\) possible
coordinates and take their union. The choice of coordinate or of an
occupied rectangle in the following count depends on the six-set. The
family itself is fixed before the six-set is chosen.

\subsection{Orders available at one coordinate}
The two keys of a word are its prefix and its next symbol. Either key
can serve as the row key. An order of their Cartesian product sorts the
words by occupied cell; a separate order of the original ground set breaks
ties inside cells. At a cyclic coordinate, row-first and column-first
orders always have disjoint restrictions.

We first use \emph{ordinary} row-first orders. For two or three occupied
rows, a signed binary outer family guarantees respectively two or four
orders. Include also the \(O(\sqrt L)\) family guaranteeing eight
orders on every four-set, from Girão, Michel and Tamitegama
\cite[Theorem~1.3]{GMT}. Thus the guaranteed numbers of outer orders are
\[
                   B(2)=2,\qquad B(3)=4,\qquad B(4)=8.
\]
Use every outer order with every signed binary order of the column
keys, applying the \emph{same} column order in each row. Include the
transposed construction. If there are \(r\) rows and the largest row has
\(M\) distinct neighbours, the number of different row-first cell orders is at least
\begin{equation}\label{eq:ordinary}
                       B(r)\,2^{\lceil\log_2 M\rceil}.
\end{equation}
One can recover the full order of the rows and the order of the \(M\)
neighbours in a largest row. Moreover, any two columns common to two
rows are compared in the same way in both. The cost of the ordinary
families per coordinate is \(O(\sqrt L\,\log(L+1))\).

Add the polynomial orders of Section~\ref{sec:orders}, with each
choice of axes. For either axis, use only the signed binary family for
the outer orders in this construction. Include both directions of a
fixed order of the original words for the final tie-breaking. Fix any
occupied rectangle on rows \(a,b\) and columns \(u,v\). The useful
consequences of the construction are as follows.
\begin{enumerate}
\item At an unequal-value cut, the two horizontal comparisons on the
rectangle are independent. If one of these rows has a third neighbour,
the trie on its three neighbours has a second branching node comparable
to the first. Its \((h,V)\) pair is different, so it supplies a third
independent sign.
\item At an equal-value cut, a derivative and its reverse give
two different vertical patterns on the rectangle. In each pattern
the row comparison changes between \(u\) and \(v\), so both are
absent from \emph{every} ordinary column-first order. Each may
accompany every signed binary outer column order.
\end{enumerate}
Only a constant number of extra types of word orders will be needed
for cells of multiplicity greater than one. We specify them below.

\subsection{Counting by the number of occupied cells}
Let \(G\) be the simple incidence graph at a cyclic coordinate of our
six-set. It has between four and six edges. A six-cycle uses all six
edges; every other possibility contains a four-cycle, that is, a rectangle.

\paragraph{Six cells.}
Each cell has one point. If \(G\) is a six-cycle, it has three row
keys and three column keys. Its three row neighbourhoods are all three
pairs of columns. Their comparisons in an ordinary row-first order thus
determine the entire common order of the columns. We have four outer row
orders times four common column orders, giving sixteen. The opposite
priority gives sixteen more.

Otherwise fix a rectangle, and let \(r,c\) count rows and columns.
Both numbers are at most four since only two edges remain outside the
rectangle. If one number is two, take \(r=2\). With \(c=3\) all six
cells of the \(2\times3\) grid are occupied and Theorem~\ref{thm:grid}
applies. With \(c=4\), both rows contain the chosen pair of columns, and
at least one row has degree at least three. Formula~\eqref{eq:ordinary}
gives at least eight row-first and sixteen column-first orders. At
an unequal-value cut, three independent horizontal signs and either
outer row order give sixteen row-first orders. At an equal-value cut,
two additional vertical patterns with four signed binary outer column
orders add eight to the ordinary counts. The total in either case is
at least \(32\).

Suppose now that \(r,c\ge3\). If both ordinary bounds are at least
sixteen, their sum suffices. A direction in which~\eqref{eq:ordinary}
is below sixteen must have three keys of maximum degree two. Call these
the rows. All three rows then have degree two. The column-first bound
is at least sixteen: otherwise every vertex on both sides would have
degree two, giving a six-cycle, whereas the chosen rectangle already
uses two rows and two columns. At an unequal-value cut we obtain four
independent horizontal sign patterns times four outer row orders, and
add the ordinary column-first count. At an equal-value cut we get
at least eight new column-first orders in addition to the ordinary
counts of at least eight and sixteen. This exhausts the simple case.

\paragraph{Five cells.}
The graph is a rectangle with one more edge; one cell is doubled.
Both axes have at least two keys and at least one has three. Let \(U,V\)
be the guaranteed numbers of signed binary outer orders on the two axes.
Thus \(\min(U,V)\ge2\) and \(\max(U,V)\ge4\). In either direction there
are at least two constant comparison patterns on the rectangle. In one
direction all four patterns can be realized, by Section~\ref{sec:orders}.
This gives at least \(2(U+V+\min(U,V))\ge16\) cell orders. Each of them
permits either tie direction in the doubled cell, for at least \(32\)
orders of the six points.

\paragraph{Four cells.}
They form a rectangle. The ordinary families give eight cell orders
using just two fixed directions per axis, in either priority. If a
single cell contains three points, append to each of the eight a signed
binary order of the ground set. There are at least four orders on that
triple, giving \(8\cdot4=32\).

It remains to consider two doubled cells. The twelve polynomial rectangle
orders from Section~\ref{sec:orders}, with either direction of a fixed
word order for ties, already give twenty-four. Every occupied cell
is an interval in each of them. We now force either independent tie
directions or eight restrictions outside that collection.

Encode the original ground elements in \(L\) bits. Divide this encoding
into blocks of \(w=\lceil\sqrt L\rceil\) bits, padding the last block.
The first differing bit of a pair of words has a \emph{tag} consisting
of the block number and the common prefix \emph{within that block}
before this bit. Choose a sign for each tag and use it to order the two
children of every node with that tag in the whole word trie. There are
at most \(\lceil L/w\rceil 2^w\) tags. Lemma~\ref{lem:sign} gives
\(O(w+\log L)\) such tie orders realizing all four assignments on any
two distinct tags. If the two doubled pairs have different tags, use
these ties with the eight ordinary cell orders to obtain \(32\).

If the tags agree, within their common block each doubled pair has one
member in each child of the same prefix. For every block index include
orders sorting \emph{first} by its value in a signed binary order, with
ties broken by an independently chosen signed binary order of the
original words. Restrict any such order to the four members of the
doubled cells. Both pairs straddle the same cut into two points on each
side. They cannot both be intervals. Figure~\ref{fig:doubled} shows
the distinction that makes the new count additive.
\DoubledFigure

If there are \(q\) block values on the six points and the largest
block-value class has size \(M\), then \(qM\ge6\). The order of the \(q\)
values and the order of that \(M\)-point class can be recovered separately.
Consequently the block-first family gives at least
\[
               2^{\lceil\log_2 q\rceil+\lceil\log_2 M\rceil}\ge8
\]
restrictions, all different from the twenty-four cell-contiguous
restrictions. This completes the count in the final case.

\subsection{Counting the permutations}\label{sec:cost}
A prefix key can be encoded in \(O(L)\) bits, and a symbol key in
\(O(L^{6/7})\) bits. In each orientation choose
\(W=\lceil L^{3/7}\rceil\). The following are the parameters for the
polynomial construction. Entries show the powers of \(L\), with rounding
as in Section~\ref{sec:orders}.
\begin{center}\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
Polynomial labels&Row bits \(S\)&Column bits \(T\)&\(D\)&\(H\)&
\(\log(K+1)\)&\(HD\)\\
\midrule
Prefixes     &\(O(L)\)&\(O(L^{6/7})\)&\(\lceil L^{2/7}\rceil\)&\(O(L^{3/7})\)&\(O(L^{5/7})\)&\(O(L^{5/7})\)\\
Next symbols &\(O(L^{6/7})\)&\(O(L)\)&\(\lceil L^{1/7}\rceil\)&\(O(L^{4/7})\)&\(O(L^{5/7})\)&\(O(L^{5/7})\)\\
\bottomrule
\end{tabular}
\end{center}
For example, in the first row \(S/D\) and \(DW\) in~\eqref{eq:labels}
are both \(O(L^{5/7})\). In the second row \(S/D=O(L^{5/7})\) and
\(DW=O(L^{4/7})\). Combining either set of polynomial rules with
signed binary outer orders costs \(O(L^{5/7}\log(L+1))\) per coordinate.
The family that gives eight outer orders on four keys is used only with
a common ordinary inner order, at cost \(O(\sqrt L\log(L+1))\) per
coordinate. In the four-cell case the extra tie rules multiply just
the eight fixed cell orders, costing \(O(\sqrt L+\log L)\) per coordinate.

The block-first orders on the original words are shared across all
coordinates. They cost \(O(\sqrt L(\log(L+1))^2)\) altogether. Finally
the initial full-alphabet family costs \(O(\log(bd+1))=O(L^{6/7})\).
Summing the per-coordinate costs over \(d=\lceil L^{1/7}\rceil\)
coordinates proves the main theorem.

\appendix
\section{The five-point endpoint and a general bound}\label{sec:five}
The incidence split has a shorter application that does not need the
polynomial construction. It explains the difference between the five- and
six-point endpoints: doubling the number of restrictions supplied by the
basic lexicographic family is already enough for five points.

\begin{proposition}\label{prop:twice}
Fix \(k\ge4\), and let \(g=2^{\lceil\log_2 k\rceil}\). Then
\[
 \begin{split}
 f_k(n,2g)&=O_k\!\left(\sqrt{\log n\,\log\log n}\right),\\
 f_k(n,t)&=\Theta_k(\sqrt{\log n})\qquad
     \text{for }g<t\le\min(2^{k-1},g+4).
 \end{split}
\]
In particular the largest \(t\) for which \(f_5(n,t)=o(\log n)\) is \(16\).
\end{proposition}
\begin{proof}
Write \(L=\lceil\log_2(n+1)\rceil\). In the alphabet-order family of
Lemma~\ref{lem:incidence}, every \(k\)-set has at least \(g\) restrictions
by Girão, Michel and Tamitegama~\cite[Lemma~3.4]{GMT}. If every incidence
graph on the set is a forest, it has at least \(2^{k-1}\), which is at
least \(2g\) for \(k\ge4\). Otherwise take a cyclic coordinate \(i\).
All the base orders keep its prefix classes contiguous. Every order
sorting first by its symbol will therefore be new on the chosen set.

For each \(i\), encode the symbols and the original words as binary
strings, giving their bit positions disjoint names. Apply one sign
assignment to both groups of positions, sorting by the signed binary
symbol order and using the signed binary word order for ties. If \(q\)
symbols occur and the largest symbol class has size \(M\), all signs
that affect the \(q\) symbols and those that affect the \(M\) words
of that class involve altogether at most \(2k\) positions. There are
\(O(L)\) available positions, so \(O_k(\log(L+1))\) assignments per
coordinate suffice by Lemma~\ref{lem:sign}. Since \(qM\ge k\), the
number of new orders is at least
\(2^{\lceil\log_2 q\rceil+\lceil\log_2 M\rceil}\ge g\).
The family has size \(O_k(L/d+\log(d+1)+d\log(L+1))\). Choose
\(d=\lceil\sqrt{L/\log(L+1)}\rceil\) for the first assertion.

For the second bound, a cycle gives at least two symbols and a
symbol class of size at least two. A fixed symbol order, a fixed word
order for ties, and their two independent reversals give four new
restrictions. This is the coordinate-first augmentation
of~\cite[proof of Theorem~1.7]{GMT}; the forest/cycle criterion makes it
available whenever the base count needs supplementing in the displayed
range. With \(d=\lceil\sqrt L\rceil\) the cost is \(O_k(\sqrt L)\).
The matching lower bound for \(t>g\) is~\cite[Theorem~1.5]{GMT}. For
\(k=5\), \(2g=16\) and \(t\ge17\) is logarithmic by~\cite[Theorem~1.3]{GMT}.
\end{proof}

\paragraph{What is still open.}
For \(13\le t\le16\), the five-point bounds above differ by a factor
of order \(\sqrt{\log\log n}\). For six points the published lower
bound and the main theorem give, for some constants \(c,C>0\) and all
sufficiently large \(n\),
\[
    c\sqrt{\log n}\ \le\ f_6(n,32)\ \le\ C(\log n)^{6/7}\log\log n.
\]
If the four growth rates in~\cite[Question~4.1]{GMT} exhaust all
possibilities, the six-point endpoint must have square-root growth.
The argument with six occupied cells also uses the fact that a cycle
longer than a rectangle consumes all six edges. The incidence graphs
for larger \(k\) can contain further edges around such a cycle.

\paragraph{A reproducible finite check.}
The source package includes \texttt{check\_cases.py}. It enumerates the
\(203^2\) pairs of set partitions of six labelled points, tests the interval
condition against all \(720\) orders, and groups the cyclic incidence
matrices up to permuting keys and interchanging axes. There are respectively
three, five and nine types with four, five and six occupied cells. A
separate enumeration of the admissible sign patterns on the \(2\times3\)
grid reproduces the three entries \(32,32,40\) of the table in
Section~\ref{sec:polygrid}. The polynomial lemma, the incidence cases and
the asymptotic size bound have direct proofs above.

\paragraph{Draft provenance.}
The proposed arguments, exposition and figures were developed with
OpenAI ChatGPT in response to prompts about Conjecture~4.2. The
manuscript is submitted as a Proofs and People project for a team
to check independently and develop for publication.

\end{document}